\documentclass[11pt,a4paper,twoside,onecolumn]{article}
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage[width=150mm,height=236mm,centering,headheight=15pt,headsep=17pt,footskip=30pt]{geometry}
\usepackage[scaled=1.055]{cochineal}
\usepackage{amsmath,mathtools,amsthm}
\usepackage[cochineal,scaled=1.045]{newtxmath}
\usepackage[expansion=false]{microtype}
\usepackage{graphicx,booktabs,xcolor,fancyhdr}

\usepackage[numbers,sort&compress]{natbib}
\usepackage[font=small,labelfont=sc,labelsep=period,margin=1em]{caption}
\definecolor{ink}{HTML}{183C58}
\definecolor{copper}{HTML}{A3441D}
\usepackage[colorlinks=true,pdfencoding=auto]{hyperref}
\hypersetup{pdfauthor={Samuil Petkov},
 pdftitle={Sharp Spectral Moments for Absolutely PPT Qutrit--Qudit States},
 pdfsubject={Spectral moment bounds for absolutely PPT states, MSC 2020 81P42, 15A42, 81P17},
 pdfkeywords={Absolute PPT, spectral moments, Renyi entropy, absolute separability}}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}
  {-2.7ex \@plus -.6ex \@minus -.3ex}{1.25ex \@plus .25ex}
  {\normalfont\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}
  {-2ex \@plus -.5ex \@minus -.3ex}{.85ex \@plus .2ex}
  {\normalfont\normalsize\bfseries}}
\renewcommand\@seccntformat[1]{\csname the#1\endcsname.\enspace}
\renewcommand\maketitle{%
  \thispagestyle{plain}%
  \begingroup\centering
  {\fontsize{19}{23}\selectfont\bfseries\@title\par}
  \vspace{12pt}%
  {\large\scshape\@author\par}
  \vspace{4pt}%
  {\small Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France\par}
  \vspace{3pt}{\small\@date\par}
  \endgroup\vspace{12pt}}
\makeatother
\renewenvironment{abstract}
  {\begin{list}{}{\leftmargin=1.6em\rightmargin=1.6em\topsep=2pt}
   \item\relax\small\noindent\textsc{Abstract.}\enspace\ignorespaces}
  {\par\smallskip\noindent\textit{2020 Mathematics Subject Classification.}\enspace
   Primary 81P42, Secondary 15A42, 81P17.\par
   \noindent\textit{Keywords.}\enspace Absolute PPT, spectral moments, R\'enyi entropy, absolute separability.\par
   \noindent\textit{Lean proofs and code.}\enspace
   \href{https://github.com/SamPetkov/appt-spectral-moments}{\textcolor{ProofLink}{\texttt{github.com/SamPetkov/appt-spectral-moments}}}%
   \end{list}\vspace{6pt}}

\definecolor{CrossRef}{HTML}{174CA0}
\definecolor{CitationGreen}{HTML}{006955}
\definecolor{ExternalLink}{HTML}{802F3E}
\definecolor{ProofLink}{HTML}{693A90}
\hypersetup{colorlinks=true,linkcolor=CrossRef,citecolor=CitationGreen,urlcolor=ExternalLink,filecolor=ProofLink,pdfborder={0 0 0}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\APPT}{\mathrm{APPT}}
\newcommand{\A}{\lambda^{(1)}}
\newcommand{\F}{\lambda^{(2)}}
\newcommand{\pos}[1]{(#1)_+}
\begin{document}
\title{Sharp Spectral Moments for\\Absolutely PPT Qutrit--Qudit States}
\author{Samuil Petkov}
\date{21 December 2026}
\maketitle
\begin{abstract}
A bipartite quantum state is absolutely PPT if its partial transpose stays positive semidefinite after every global unitary transformation. On $\CC^3\otimes\CC^n$, $n\ge3$, we determine the largest possible value of $\Tr(\rho^p)$ among such states for every real $p\ge2$. The same formula gives the minimum R\'enyi entropy of order $p$. A maximizing spectrum can be chosen from two families. In the first, one eigenvalue is three times the others. In the second, the eigenvalues take two values in the ratio two to one. Let $n_*(p)$ be the first dimension $n$ at which the second family gives a larger moment. We find $n_*(2)=9$ and $n_*(p)\sim(e/3)p(3/2)^p$ as $p\to\infty$.
We prove the bound by adding one inequality to a spectral relaxation and comparing truncated quadratic moments on its 131 generating rays. Lean checks the spectral inequalities. The passage to quantum states uses Hildebrand's characterization. In dimensions $3\otimes3$, $3\otimes4$ and $3\otimes5$, neither family is optimal for orders sufficiently close to one.
\end{abstract}
\section{Spectral moments and entanglement}\label{sec:intro}

A density matrix $\rho$ is positive semidefinite and has trace one. Its purity is $\Tr(\rho^2)$. Partial transposition $\Gamma$ transposes the second factor in a fixed product basis, so $(A\otimes B)^\Gamma=A\otimes B^{\mathsf T}$. A separable state is a convex combination of product states and therefore has positive semidefinite partial transpose (PPT)~\mbox{\cite{peres,horodecki}}. A negative eigenvalue of the partial transpose certifies entanglement. We call $\rho$ \emph{absolutely PPT} (APPT) if $(U\rho U^*)^\Gamma\succeq0$ for every unitary $U$ on the full tensor product. Absolute separability means that every such conjugate is separable.

Suppose $\rho$ acts on $\CC^3\otimes\CC^9$ and has purity greater than $1/24$.
For some global unitary $U$, the partial transpose of $U\rho U^*$ has a negative eigenvalue. The number $1/24$ is sharp. A state with nine eigenvalues $1/18$ and eighteen eigenvalues $1/36$ has exactly that purity, yet every global unitary leaves it with a positive semidefinite partial transpose. We ask how the cutoff changes if we know a different moment of the spectrum.

Write $d=3n$, with $n\ge3$, and order the eigenvalues as $\lambda_1\ge\cdots\ge\lambda_d\ge0$. For $p>1$ define the moment and the R\'enyi entropy by
\begin{equation}\label{eq:moment-renyi}
 m_p(\lambda)=\Tr(\rho^p)=\sum_{j=1}^d\lambda_j^p,
 \qquad H_p(\lambda)=\frac{\log m_p(\lambda)}{1-p}.
\end{equation}
All logarithms are natural. For integer $p$, the expectation of a cyclic permutation on $p$ copies gives $m_p$~\cite{ekert2002}. Write $\APPT_{3,n}$ for the set of APPT states. Let $M_p(n)$ be the largest moment on this set. A measured moment above $M_p(n)$ guarantees that a global unitary can produce a negative partial transpose. A lower value need not decide whether such a unitary exists.

\subsection{Two candidate spectra}

An exponent in square brackets indicates a multiplicity. For $3\le k\le d-6$, put
\[
 \A(d)=\frac{(3,1^{[d-1]})}{d+2},
 \qquad
 \F(d,k)=\frac{(2^{[k]},1^{[d-k]})}{d+k}.
\]
Their moments are
\begin{equation}\label{eq:two-families}
 A_p(d)=\frac{3^p+d-1}{(d+2)^p},\qquad
 F_p(d,k)=\frac{d+(2^p-1)k}{(d+k)^p}.
\end{equation}
At $n=9$ and $p=2$, the second family gives $F_2(27,9)=1/24$, just above $A_2(27)=35/841$. For the same $n$ at $p=3$, the first family gives the larger moment. The maximizing spectrum therefore depends on which moment we measure.

Hildebrand characterized APPT spectra by matrix inequalities~\cite{hildebrand2007}. In qubit--qudit systems, Johnston showed that absolute separability and APPT coincide~\cite{johnston2013}. Z.~Song and Chen studied the extreme points of these sets~\cite{songchen2025}. Ahiable, Kothakonda and Winter developed the geometry of absolute spectral constraints~\cite{akw2026}. Tran used a polyhedral relaxation to bound purity and entropy~\cite{tranentropy}. For two qutrits, the purity value $17/121$ appears in Chen and Klco~\cite{chenklco2026}. Tran discusses a gap in their first version and gives an independent proof for all $3\otimes n$ systems~\cite[p.~2 and Theorem~A]{tranqutrit2026}. The optimal spectrum for purity changes from $\A(d)$ to $\F(d,n)$ at $n=9$.

Y.~Song obtained the exact third, fourth and fifth moments and their equality cases~\cite{song2026}. The first dimensions at which the second family gives a larger moment are $14$, $23$ and $38$, respectively. Song used five linear inequalities for the purity calculation and four for the higher integer moments. For orders just above two, even the five inequalities can give too large an upper bound.

\begin{theorem}[Sharp moment and entropy bounds]\label{thm:main}
For every real $p\ge2$ and integer $n\ge3$,
\begin{equation}\label{eq:main-bound}
 M_p(n)=\max\left\{A_p(3n),\ \max_{3\le k\le 3n-6}F_p(3n,k)\right\},
\end{equation}
where $k$ is an integer. The minimum R\'enyi entropy over APPT states is
\begin{equation}\label{eq:renyi-bound}
 \min_{\rho\in\APPT_{3,n}}H_p(\rho)=\frac{\log M_p(n)}{1-p}.
\end{equation}
Both extrema have the same values if one restricts to absolutely separable states.
\end{theorem}

We give a maximizing spectrum for each $p$ and $n$. A full classification of equality cases is left open. The negative factor $1/(1-p)$ in~\eqref{eq:moment-renyi} makes the entropy assertion immediate once the moment bound is proved.

\subsection{The spectral criterion and attainment}

Since global unitary conjugation ranges over the entire unitary orbit, the APPT condition depends only on the eigenvalues. Set
\[
 b=(b_1,\ldots,b_9)=(\lambda_1,\lambda_2,\lambda_3,
 \lambda_{d-5},\lambda_{d-4},\lambda_{d-3},\lambda_{d-2},\lambda_{d-1},\lambda_d).
\]
By Hildebrand's criterion~\cite[Corollary~4, Eq.~(5)]{hildebrand2007}, an ordered nonnegative spectrum of trace one is APPT exactly when both matrices below are positive semidefinite.
\begin{equation}\label{eq:L1L2}
\begin{aligned}
 L_1(b)&=\begin{pmatrix}
 2b_9&b_8-b_1&b_6-b_2\\
 b_8-b_1&2b_7&b_5-b_3\\
 b_6-b_2&b_5-b_3&2b_4
 \end{pmatrix},\\[3pt]
 L_2(b)&=\begin{pmatrix}
 2b_9&b_8-b_1&b_7-b_2\\
 b_8-b_1&2b_6&b_5-b_3\\
 b_7-b_2&b_5-b_3&2b_4
 \end{pmatrix}.
\end{aligned}
\end{equation}
For $\A(d)$ both matrices, multiplied by $d+2$, have diagonal entries $2$ and only two nonzero off-diagonal entries, $-2$ at positions $(1,2)$ and $(2,1)$. For $\F(d,k)$ both matrices, multiplied by $d+k$, have diagonal entries $2$ and all other entries $-1$. Their eigenvalues are respectively $(0,2,4)$ and $(0,3,3)$. This proves attainment once we have the upper bound.

Tran's sufficient condition for absolute separability in this dimension is
$\lambda_1+\lambda_2\le2\lambda_d+\lambda_{d-1}+\lambda_{d-2}$~\cite[Theorem~C]{trangeneral2026}.
Both spectra satisfy it with equality. Since absolute separability implies APPT, the same extremal values follow for the smaller class.

\section{Why a sixth inequality is needed}\label{sec:polytope}

To bound the moment we use only $L_1\succeq0$. Define the successive differences $z_i=b_i-b_{i+1}$ for $1\le i\le8$, with $z_9=b_9$. Then $b_i=\sum_{j=i}^9z_j$. Each vector $v\in\RR^3$ gives a necessary linear inequality $h_v(z)=v^{\mathsf T}L_1(b)v/2\ge0$. Song's five directions~\cite{song2026} are
\begin{equation}\label{eq:V5}
 (1,1,0),\quad (1,1,1),\quad (2,1,0),\quad (2,2,1),\quad (3,3,1).
\end{equation}
Let $C_r$ be the cone of nonnegative $z$ satisfying the first $r$ inequalities, and $K_r(d)$ the ordered nonnegative spectra of trace one whose differences lie in $C_r$.

\begin{proposition}\label{thm:K5-fail}
The maximum of $m_p$ on $K_5(27)$ exceeds the right side of~\eqref{eq:main-bound} for every $p$ in some interval $(2,2+\delta)$.
\end{proposition}
\begin{proof}
The ray $z_*=(0,3,0,0,0,0,0,0,2)$ passes all five tests. Its normalized spectrum is $Z_d=(5,5,2^{[d-2]})/(2d+6)$. At $d=27$, $m_2(Z_{27})=F_2(27,9)=1/24$. The other candidates have strictly smaller purity, as one sees by differentiating $F_2(27,k)$ in $k$. Moreover,
\begin{equation}\label{eq:super2-deriv}
 \left.\frac{d}{dp}m_p(Z_{27})\right|_{p=2}
 =-\frac{\log10800}{72}>-\frac{\log11664}{72}
 =\left.\frac{d}{dp}F_p(27,9)\right|_{p=2}.
\end{equation}
The strict inequalities against the other finitely many candidates persist by continuity.
\end{proof}

The eigenvector $(\sqrt2,1,1)$ of $L_1$ for $Z_d$ has eigenvalue $(4-3\sqrt2)/(2d+6)<0$. Replacing $\sqrt2$ by $3/2$ and clearing the denominator gives $v_6=(3,2,2)$. The resulting inequality is
\begin{equation}\label{eq:v6}
 h_{v_6}(z)=-6z_1-12z_2-16z_3-12z_4-8z_5-2z_6+2z_7+8z_8+17z_9\ge0.
\end{equation}
In particular $h_{v_6}(z_*)=-2$. The argument below shows that the extra inequality suffices for every real $p\ge2$.

\subsection{From nine differences to a full spectrum}

We construct the rays by the double description method~\cite{dd}. Start with the coordinate rays. When imposing a new inequality $h\ge0$, retain all rays with $h\ge0$ and add $h(u)v-h(v)u$ for each pair with $h(u)>0>h(v)$. To see why these suffice, write a point as a nonnegative sum of old rays. The total positive contribution to $h$ covers the total deficit. Match each deficit against the available positive terms. Every matched pair gives a multiple of the new boundary ray and the unmatched terms already satisfy the inequality.

After removing redundant generators, the counts in order are
\begin{equation}\label{eq:ray-counts}
 9\longrightarrow15\longrightarrow31\longrightarrow49
 \longrightarrow56\longrightarrow85\longrightarrow131.
\end{equation}
Of the first 85 rays, 23 violate the sixth inequality. The last step retains 62 rays and adds 69. The computation checks that every required pair lies in the cone generated by the retained list. Only generation is needed in the proof.

For each generator $z$, let $s_i=\sum_{j=i}^9z_j$. Form a vector $y(z,k)$ by repeating $s_1,\ldots,s_9$ with multiplicities
\[
 1,\ 1,\ k-2,\ d-5-k,\ 1,\ 1,\ 1,\ 1,\ 1 .
\]
Write $T(z,k)$ for its sum and $x(z,k)=y(z,k)/T(z,k)$. The parameter $k$ marks the last position in the block of value $s_3$.

Suppose $\lambda\in K_6(d)$ and decompose its differences as $\sum_z a_z z$ with $a_z\ge0$. For $\lambda_3>\lambda_{d-5}$ define
\[
 w_k=\frac{\lambda_k-\lambda_{k+1}}{\lambda_3-\lambda_{d-5}},
 \qquad 3\le k\le d-6 .
\]
The weights sum to one. If the denominator vanishes, take $w_3=1$ and the remaining weights zero. Then
\begin{equation}\label{eq:conic-decomp}
 \lambda=\sum_{z,k}a_z w_k\,y(z,k)
        =\sum_{z,k}a_z w_k T(z,k)\,x(z,k).
\end{equation}
Indeed, for $3\le j\le d-5$ the reconstructed entry is
$\lambda_{d-5}+(\lambda_3-\lambda_{d-5})\sum_{k\ge j}w_k=\lambda_j$.
The other entries follow directly from the nine differences. Taking traces shows that the second sum in~\eqref{eq:conic-decomp} is a convex combination. Hence
\begin{equation}\label{eq:conic-transfer}
 m_p(\lambda)\le\max_{z,\,3\le k\le d-6} m_p(x(z,k)).
\end{equation}
Two rays, $(2,0,0,0,0,0,0,0,1)$ and $(0,0,1,0,0,0,0,0,1)$, yield $\A$ and $\F$. We now bound the other 129.

\section{Comparing all orders at once}\label{sec:order2}

For $u\in\RR$ put $u_+=\max(u,0)$. For a spectrum $x$ define
$E_x(t)=\sum_j\pos{x_j-t}^2$. The value at zero is the purity. As $t$ increases, eigenvalues below $t$ cease to contribute.

\begin{lemma}\label{lem:order2}
Suppose $x,\mu,\nu$ are spectra and $0\le\theta\le1$. If
\begin{equation}\label{eq:excess-dom}
 E_x(t)\le (1-\theta)E_\mu(t)+\theta E_\nu(t)
 \quad\text{for all }t\ge0,
\end{equation}
then $m_p(x)\le(1-\theta)m_p(\mu)+\theta m_p(\nu)$ for every real $p\ge2$.
\end{lemma}
\begin{proof}
For $p=2$ take $t=0$. For $p>2$ integrate~\eqref{eq:excess-dom} against a nonnegative weight, using the identity
\begin{equation}\label{eq:excess-sq-integral}
 u^p=\frac{p(p-1)(p-2)}{2}\int_0^\infty t^{p-3}\pos{u-t}^2\,dt,\qquad u\ge0.
\end{equation}
Expanding the square on $[0,u]$ proves the formula. The integral converges at zero even for $2<p<3$.
\end{proof}

The same proof compares $\sum_j\varphi(x_j)$ for $C^2$ functions with $\varphi(0)=\varphi'(0)=0$ and nonnegative, nondecreasing $\varphi''$. Indeed, integrate the squared positive parts against the measure $\tfrac12\,d\varphi''$ and add $\tfrac12\varphi''(0)u^2$.

\begin{lemma}[Two levels]\label{lem:pure-master}
Let $\mu$ have just two values $b<a$ and let $x$ be a spectrum of the same length $d$. If $x_1\le a$ and $m_2(x)\le m_2(\mu)$, then $E_x(t)\le E_\mu(t)$ for all $t\ge0$.
\end{lemma}
\begin{proof}
For $0\le t\le b$, expanding the square gives
\[
 E_x(t)\le m_2(x)-2t+dt^2\le m_2(\mu)-2t+dt^2=E_\mu(t).
\]
For $b<t\le a$ and $0\le u\le a$,
$\pos{u-t}\le\frac{a-t}{a-b}\pos{u-b}$, with equality at $u=a,b$.
Square, sum and apply the first case at $b$. Both sides vanish for $t>a$.
\end{proof}

\subsection{The finite computation}

We describe the rational tests used in the computer-assisted part of the proof. They compare spectra for unbounded $n$ and use no sampling in $p$. Let $T=\sum_j y_j$ and $N=\sum_j y_j^2$ for the vector $y=y(z,k)$ in Section~\ref{sec:polytope}. Both are affine in $d,k$ because their entries are fixed and their multiplicities are affine. Thus $x_1=s_1/T$ and $m_2(x)=N/T^2$.

First, the linear inequality $(d+2)s_1\le3T$ holds for all 131 generators. To check a linear inequality on $d\ge9$, $3\le k\le d-6$, substitute $k=3+u$, $d=9+u+v$ with $u,v\ge0$ and check the three coefficients. For $3\le n\le8$, every generator other than the one giving $\A$ satisfies
\[
 (d+2)^2 N < (d+8)T^2 .
\]
This takes $2\,985$ exact comparisons, counting only $k=3$ when $s_3=s_4$, since then $y$ is independent of $k$. Lemma~\ref{lem:pure-master} bounds all moments in these dimensions by $A_p(d)$.

For $d\ge27$, the remaining 129 generators split into four groups. Their counts and sufficient conditions are as follows.
\begin{center}
\begin{tabular}{@{}rl l@{}}
\toprule
Count & Test & Bound on $m_p(x)$\\
\midrule
73 & $2d s_1\le3T$, \ $8d N\le9T^2$ & $F_p(d,n)$\\
28 & $s_3=s_4$, \ $(d+2)^2 N\le(d+8)T^2$ & $A_p(d)$\\
27 & Inequality~\eqref{eq:excess-dom} with $\mu=\A(d)$, $\nu=\F(d,k')$ & $\max\{A_p(d),F_p(d,k')\}$\\
1 & Separate argument below & $\max\{A_p(d),F_p(d,n)\}$\\
\bottomrule
\end{tabular}
\end{center}
The first two lines use Lemma~\ref{lem:pure-master}. In the first line, $\F(d,n)$ has largest entry $3/(2d)$ and purity $9/(8d)$. The third line uses Lemma~\ref{lem:order2}. In each such comparison $k'$ is $k$ or $n$, and $\theta=c_0+c_1k/d$ for fixed rational $c_0,c_1$. For example, the ray $(0,3,2,0,0,0,0,0,4)$ uses $k'=k$ and $\theta=1/2+k/(4d)$. Table~\ref{tab:mixtures} lists all choices.

Here is how the third test reduces to polynomial inequalities. Write $a_1=3/(d+2)$, $b_2=1/(d+k')$, $a_2=2b_2$, and set $D(t)=(1-\theta)E_\mu(t)+\theta E_\nu(t)-E_x(t)$. For $t\le b_2$ with $t\ge0$, both reference spectra retain all entries, so $D(t)\ge D(0)$ by expansion. At $t\ge a_2$ only the largest reference entry can contribute. On $[a_2,a_1]$ use
\[
 \pos{u-t}\le\frac{a_1-t}{a_1-a_2}\pos{u-a_2}\qquad(0\le u\le a_1).
\]
It follows that $D(a_2)\ge0$ suffices there. Beyond $a_1$ all terms vanish.

Inside $[b_2,a_2]$ split at each level $s_i/T$ lying in the interval. On any resulting interval $[u,v]$ write $D(t)=Q(t)$, a quadratic. Verify $Q(u),Q(v)\ge0$. If $Q$ is convex, the additional sufficient test is $2Q(u)+(v-u)Q'(u)\ge0$. Indeed, for $t=u+r(v-u)$ the three coefficients of $(1-r)^2,r(1-r),r^2$ are exactly $Q(u)$, this middle expression and $Q(v)$. If $Q$ is concave, the endpoints suffice.

The checks clear only denominators of known sign. For example, on the full parameter region set $d=27+s$ and $k=3+(18+s)r$, where $s\ge0$ and $0\le r\le1$. Write each coefficient of $s^j$ in the Bernstein basis $\binom{m}{i}r^i(1-r)^{m-i}$. Nonnegative coefficients certify a nonnegative polynomial. The calculation subdivides the region when the ordering of the levels changes. If the interval reduces to a point, we check the value directly. It verifies all 27 inequalities at zero, nine intervals at fixed dimension and 283 symbolic subintervals. Section~\ref{sec:verification} identifies the exact checks.

\subsection{The remaining generator}

The last ray, $R_5=(5,1,0,0,0,0,0,0,3)$, gives the spectrum $(9,4,3^{[d-2]})/(3d+7)$. We give the comparison explicitly. Put $u=(4/3)^p-1$ and
\[
 R=\frac{3^p+d-1+u}{(d+7/3)^p},\qquad
 B_p=d^{p-1}F_p(d,n)=\frac{(3/2)^p+2(3/4)^p}{3}.
\]
For $d\le33$, the difference $(d+8)(3d+7)^2-(9d+79)(d+2)^2=d(33-d)+76$ is positive. Lemma~\ref{lem:pure-master} therefore gives $R\le A_p(d)$. Assume $d\ge36$. Bernoulli's inequality yields two useful comparisons,
\begin{align}
 3(d+2)u\le p(3^p+d-1)&\quad\Longrightarrow\quad R\le A_p(d),\label{eq:testA}\\
 d^{p-1}R&\le\frac{3^p+d-1+u}{d+7p/3}.\label{eq:testB}
\end{align}
The first follows by factoring $(d+2)^p$ from the denominator, the second by factoring $d^p$.

For $2\le p\le5/2$ take $D=36$ and $m=5/2$. For $5/2\le p\le3$ and $d\ge45$ take $D=45$ and $m=3$. The fraction on the right of~\eqref{eq:testB} decreases with $d$ since $3^p-1+u>7p/3$. It suffices to compare it at $d=D$ with $B_p$. Multiplying out, this asks for
\[
 (3D-6)(2/3)^p+3\cdot2^p+3(8/9)^p
 \le (D+7p/3)(1+2\cdot2^{-p}).
\]
Replace $2^{-p}$ on the right by the lower bound $2^{-m}(1+0.693(m-p))$, from the tangent at $m$. The left side minus the new right side is convex. Its values at the two endpoints are less than $-0.32,-0.40$ for $D=36$ and less than $-1.92,-0.67$ for $D=45$. These strict bounds follow by squaring to enclose $\sqrt2,\sqrt3$ to six decimal places and using $\log 2>0.693$.

For $36\le d\le42$ and $5/2\le p\le3$, use~\eqref{eq:testA}. The left side minus the right side increases in $d$ because $3u>p$. At $d=42$ it is bounded above by
\[
 132u-41p-3^{5/2}\bigl(5/2+(7/2)(p-5/2)\bigr),
\]
using the tangent to $p\,3^p$ at $5/2$ and $\log 3>1$. This upper bound is convex and negative at both endpoints.

Finally take $p\ge3$. When the condition in~\eqref{eq:testA} fails,~\eqref{eq:testB} gives $d^{p-1}R\le3u/p$. To compare this with $B_p$, divide by $(3/2)^p/3$. We need
\[
 \frac9p\bigl((8/9)^p-(2/3)^p\bigr)
 =9\int_{2/3}^{8/9} t^{p-1}\,dt\le1+2^{1-p}.
\]
The integral with its prefactor decreases in $p$ and is convex. At $p=4$ it is below one, settling $p\ge4$. On $[3,4]$ it lies below the tangent to the right side at $3$, since it does so at both endpoints. This proves the final comparison and completes the proof of Theorem~\ref{thm:main}.

\section{The dimension at which the maximizing spectrum changes}\label{sec:switching}

Define $n_*(p)$ as the first integer $n\ge3$ for which a ratio-two spectrum gives a strictly larger moment than $\A(3n)$. To separate the dimension from the multiplicity put $\alpha=k/d$. Then
\[
 d^{p-1}F_p(d,k)=g_p(\alpha)=\frac{1+(2^p-1)\alpha}{(1+\alpha)^p},
 \qquad
 d^{p-1}A_p(d)=h_p(d)=\left(\frac d{d+2}\right)^p\left(1+\frac{3^p-1}{d}\right).
\]
Since $g_p(1/3)>1$ by strict convexity and $h_p(d)\to1$, the first such $n$ exists. The derivative of $g_p$ changes sign once, from positive to negative. Its maximizing argument and value on $\alpha>0$ are
\begin{equation}\label{eq:G-def}
 \alpha_*=\frac{2^p-p-1}{(p-1)(2^p-1)},\qquad
 G(p)=\frac{(p-1)^{p-1}(2^p-1)^p}{p^p(2^p-2)^{p-1}} .
\end{equation}
Thus only the two integers bracketing $d\alpha_*$ need to be tested, after restricting them to $[3,d-6]$.

\begin{theorem}\label{thm:switching}
For real $p\ge8$, the equation $h_p(D)=G(p)$ has exactly one solution $D_*(p)$ in $D\ge9$. Writing $G=G(p)$, we have
\begin{equation}\label{eq:D-bounds}
\begin{aligned}
 \frac{3^p}{G}-2p-2 &<D_*(p)<\frac{3^p-1}{G-1},\\
 \frac{3^p}{G}-2p-2 &<3n_*(p)\le\frac{3^p-1+2^p}{G-1}+3 .
\end{aligned}
\end{equation}
In particular,
\begin{equation}\label{eq:nstar-asymp}
 D_*(p)/3\sim n_*(p)\sim \frac e3\,p\,(3/2)^p
 \qquad (p\to\infty).
\end{equation}
\end{theorem}

\begin{proof}
For $p\ge2$,
\begin{equation}\label{eq:G-bounds}
 \frac{2^p}{ep}<G(p)<
 \frac{2^p}{e(p-1)}\exp\left(\frac{p-1}{2^p-2}\right).
\end{equation}
Indeed, factor $G$ as
\[
 \frac{2^p}{p}(1-1/p)^{p-1}(1-2^{-p})
             \left(1+\frac1{2^p-2}\right)^{p-1}.
\]
The product of the last two factors exceeds one already with the last exponent replaced by one. Use $(1-1/p)^{p-1}>e^{-1}$ for the lower bound and $(1-1/p)^p<e^{-1}$ and $1+x\le e^x$ for the upper bound.

Now $p\ge8$ and $1<G<2^p/(p-1)$. For $9\le D\le2p$,
\[
 h_p(D)>(9/11)^p\,3^p/(2p)>G,
\]
because $(27/22)^p>3\ge 2p/(p-1)$. For $D\ge 2p$ the derivative of $h_p$ has the sign of
$2(p-1)(3^p-1)-(3^p-2p-1)D$, which is negative since $3^p>2p^2+1$.
At $D=(3^p-1)/(G-1)$ we have $h_p(D)<G$. This proves uniqueness and the first upper bound.

If $D\ge9$ and $h_p(D)\le G$, then $D>2p$. By Bernoulli's inequality,
\[
 G>\left(1-\frac{2p}{D+2}\right)\frac{3^p}{D}.
\]
Thus $Q(D)=GD(D+2)-3^p(D+2-2p)>0$. But $Q(2p)<0$, because
$2p(p+1)G<3^p$ by $G<2^p/(p-1)$ and $(3/2)^p>3p$ for $p\ge8$.
The quadratic has the same value at $2p$ and $3^p/G-2-2p$ by symmetry. Hence $D>3^p/G-2-2p$. Apply this to $D_*(p)$ and to $3n_*(p)$.

For the integer upper bound take the first multiple $d_1$ of three strictly above $(3^p-1+2^p)/(G-1)$. Set $k_0=\lfloor d_1\alpha_*\rfloor$. This is admissible since $1/(2(p-1))<\alpha_*<1/(p-1)$ and $d_1>(p-1)(3/2)^p$. Rounding down reduces the numerator of $g_p$ by less than $2^p/d_1$ and can only reduce the denominator. Therefore
\[
 g_p(k_0/d_1)>G-2^p/d_1>1+(3^p-1)/d_1>h_p(d_1).
\]
This gives~\eqref{eq:D-bounds}. Since $G(p)\sim 2^p/(ep)$ by~\eqref{eq:G-bounds}, both bounds have the stated asymptotic form.
\end{proof}

For integer $p\ge2$, two adjacent multiplicities never tie. If they did, coprimality of $d+k$ and $d+k+1$ would force $(d+k)^p$ to divide $d+(2^p-1)k$. This positive integer is less than $2^p(d+k)<(d+k)^p$, since $d+k\ge12$. Unimodality now gives a unique best ratio-two multiplicity. For real orders, the possible ties between either two adjacent multiplicities or the two families form at most a countable set. For fixed $d,k$, the difference is analytic and its largest exponential base has a nonzero coefficient. Its zeros are isolated.

\begin{table}[htbp]
\centering
\caption{First dimension $n_*$ at which the second family gives a larger moment, total dimension $d_*=3n_*$ and optimal multiplicity $k_*$ there. The first four orders recover Tran~\cite{tranqutrit2026} and Song~\cite{song2026}.}
\label{tab:nstar}
\small

\begin{tabular}{rrrr@{\qquad\quad}rrrr}
\toprule
$p$ & $n_*(p)$ & $d_*(p)$ & $k_*(p)$ & $p$ & $n_*(p)$ & $d_*(p)$ & $k_*(p)$ \\
\midrule
2  & 9     & 27     & 9    & 12 & 1\,351  & 4\,053   & 367   \\
3  & 14    & 42     & 12   & 13 & 2\,202  & 6\,606   & 550   \\
4  & 23    & 69     & 17   & 14 & 3\,567  & 10\,701  & 822   \\
5  & 38    & 114    & 24   & 15 & 5\,747  & 17\,241  & 1\,231 \\
6  & 63    & 189    & 34   & 16 & 9\,217  & 27\,651  & 1\,843 \\
7  & 106   & 318    & 50   & 17 & 14\,720 & 44\,160  & 2\,760 \\
8  & 179   & 537    & 74   & 18 & 23\,423 & 70\,269  & 4\,133 \\
9  & 300   & 900    & 111  & 19 & 37\,146 & 111\,438 & 6\,191 \\
10 & 499   & 1\,497 & 165  & 20 & 58\,736 & 176\,208 & 9\,274 \\
11 & 824   & 2\,472 & 246  &    &         &          &       \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:nstar} uses integer arithmetic after clearing denominators. At the proposed switch, one compares $A_p$ with $F_p$ at the integers bracketing $d\alpha_*$. To exclude every smaller dimension at once, use $g_p\le G$ and the fact that $h_p$ has no interior minimum. It suffices to check $h_p(9)$ and $h_p(3n_*(p)-3)$ against $G$.

\section{Orders below two}\label{sec:sharpness}

The failure of the five-cut test alone says little about APPT spectra. For example, $Z_{21}$ at $p=3/2$ exceeds both candidate families, just as $Z_{27}$ does at $p=33/16$. Neither spectrum satisfies the first matrix inequality. At $d=27$, comparing $Z_{27}$ with $\A(27)$ gives a crossing in $(2.091,2.092)$. These comparisons concern the five linear tests alone.

\begin{proposition}\label{thm:sub2-appt}
For each $n=3,4,5$, the APPT spectrum $\lambda_{\rm rd}(d)=(1^{[d-1]},0)/(d-1)$ has larger moment than every spectrum in~\eqref{eq:two-families} for all $p>1$ sufficiently close to one.
\end{proposition}
\begin{proof}
Both matrices in~\eqref{eq:L1L2} equal $\operatorname{diag}(0,2,2)/(d-1)$. At $p=1$ all moments are one. Their derivatives there are the negatives of the von Neumann entropies, with $0\log0=0$. These entropies are
\[
 \log(d-1),\qquad
 \log(d+2)-\frac{3\log3}{d+2},\qquad
 \log(d+k)-\frac{2k\log2}{d+k}
\]
for $\lambda_{\rm rd}$, $\A$ and $\F$, respectively. For $d=9,12,15$ the first is strictly smallest. Equivalently, the integer comparisons are
\[
 27(d-1)^{d+2}<(d+2)^{d+2},\qquad
 4^k(d-1)^{d+k}<(d+k)^{d+k}\quad(3\le k\le d-6).
\]
These require only three tests for the first family and twelve for the second. The derivative of the rank-deficient moment is therefore strictly larger, and the set of competitors is finite.
\end{proof}

At $n=3$ this strict comparison still holds at $p=11/10$. For $n=3,4,5$ respectively, crossings against $\A$ occur in
$(1.153,248/215)$, $(1.055,699/662)$ and $(1.003,1.004)$. The endpoint tests use rational bounds on real powers. At $n=6$, $20^{20}<27\cdot17^{20}$ reverses the entropy comparison with $\A$. These examples leave the optimal moment for general $1<p<2$ undetermined.

\section{Proofs and computation}\label{sec:verification}

The Lean project \texttt{APPTAllP} starts with a nonnegative spectrum in nonincreasing order, with trace one. In \texttt{AllRays.lean}, the theorem \texttt{L1\_psd\_spectrum\_moment\_bound\_all\_p} establishes the upper bound in Theorem~\ref{thm:main} using only $L_1\succeq0$. The same file proves the entropy inequality and verifies both matrix tests for the two candidate families. The equivalence between the matrix tests and the unitary definition of APPT comes from Hildebrand~\cite{hildebrand2007}. The claim about absolute separability uses Tran~\cite{trangeneral2026}. Both are external to Lean.

The formalization checks generation by the listed rays, the moment comparisons, the dimension bounds and the limits in Theorem~\ref{thm:switching}. It verifies orders 2 through 10 in Table~\ref{tab:nstar}, the five-cut example on an interval above two and at $p=3/2$, and the rank-deficient example near one at $n=3$. The text gives independent arguments for some steps, including the last comparison for $R_5$. All 14 modules passed kernel replay in Lean 4.31.0. The 41 audited declarations use only standard Lean axioms.

The separate rational checker \texttt{verify\_all\_p\_exact.py} recomputes the ray lists, tests the polynomial inequalities, checks Table~\ref{tab:nstar} through order 20 and verifies the rational comparisons in Section~\ref{sec:sharpness}. The text proves the higher-dimensional rank-deficient cases and the countability argument. 
\paragraph{Acknowledgements.}
Gemini and OpenAI Codex assisted with the mathematical analysis, implementation, verification and writing.

\begin{table}[htbp]
\centering
\caption{Mixtures for the 27 generators requiring both reference spectra. Each row gives the primitive ray $z$, multiplicity $k'$ and weight $\theta=(a+bk/d)/100$ of $\F(d,k')$ in~\eqref{eq:excess-dom}.}\label{tab:mixtures}
\small
\begin{tabular}{@{}lrrr@{\quad}lrrr@{}}
\toprule
$z$ & $k'$ & $a$ & $b$ & $z$ & $k'$ & $a$ & $b$\\
\midrule
$(0,0,3,0,0,1,0,0,3)$ & $k$ & $90$ & $0$ & $(3,0,3,0,0,0,0,0,4)$ & $k$ & $60$ & $30$\\
$(0,0,7,0,3,0,0,0,8)$ & $k$ & $85$ & $0$ & $(3,7,0,0,0,0,0,0,6)$ & $n$ & $10$ & $0$\\
$(0,0,9,0,3,1,0,0,10)$ & $k$ & $85$ & $0$ & $(5,0,1,0,0,0,3,0,3)$ & $k$ & $50$ & $0$\\
$(0,0,10,0,0,0,0,3,8)$ & $k$ & $97$ & $0$ & $(5,0,9,0,0,0,2,0,10)$ & $k$ & $90$ & $0$\\
$(0,0,11,0,0,0,3,0,10)$ & $k$ & $95$ & $0$ & $(6,5,0,0,0,0,0,0,6)$ & $n$ & $5$ & $0$\\
$(0,0,13,0,8,0,0,0,16)$ & $k$ & $80$ & $0$ & $(7,0,9,0,0,0,0,2,10)$ & $k$ & $80$ & $10$\\
$(0,0,21,0,0,5,3,0,20)$ & $k$ & $90$ & $0$ & $(7,0,15,0,0,0,22,0,14)$ & $k$ & $75$ & $0$\\
$(0,0,24,0,0,7,0,3,22)$ & $k$ & $90$ & $0$ & $(8,0,1,0,0,0,0,3,3)$ & $k$ & $40$ & $0$\\
$(0,1,2,2,0,0,0,0,4)$ & $k$ & $70$ & $0$ & $(11,0,1,0,0,0,0,0,6)$ & $n$ & $0$ & $100/3$\\
$(0,3,2,0,0,0,0,0,4)$ & $k$ & $50$ & $25$ & $(17,0,5,0,0,0,0,0,12)$ & $k$ & $20$ & $40$\\
$(0,3,6,0,0,2,0,0,8)$ & $k$ & $80$ & $0$ & $(21,0,57,0,0,0,94,0,50)$ & $k$ & $70$ & $0$\\
$(0,17,0,0,0,0,0,0,12)$ & $n$ & $10$ & $0$ & $(29,0,15,0,0,0,0,22,14)$ & $k$ & $70$ & $0$\\
$(1,0,5,0,2,0,0,0,6)$ & $k$ & $85$ & $0$ & $(115,0,57,0,0,0,0,94,50)$ & $k$ & $65$ & $0$\\
$(1,1,1,0,0,0,0,0,2)$ & $k$ & $25$ & $45$ &  & & & \\
\bottomrule
\end{tabular}
\end{table}

\end{document}